\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{1F4E79}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={Two versus Three Controls in Rank Tests with Missing Outcomes},pdfauthor={Ryan Saklad}}
\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\W}{\mathrm{W}[1]}
\newcommand{\FPT}{\mathrm{FPT}}
\newcommand{\Pmax}{p^{\star}}
\newcommand{\I}[1]{\mathbf{1}\{#1\}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\cref}[1]{Theorem~\ref{#1}}

\title{\vspace{-2.8em}Two versus Three Controls in Rank Tests\\with Missing Outcomes}
\author{Ryan Saklad}
\date{December 2026\vspace{-.8em}}
\begin{document}
\maketitle

\begin{abstract}
\noindent
A trial has a known list of eligible assignments and $k$ missing outcomes.
How large can the exact upper-tail randomization $p$-value of the treated rank sum
be over all completions of those outcomes? With ordinary midranks the answer
can change a $5\%$ decision even when both extreme completions agree.
We show that with two controls per assignment one can find the maximum
in $4^k$ times a polynomial in the input length, allowing rational assignment
probabilities. For each fixed number of controls from three on, the decision
problem for a uniform list is $\W$-complete in $k$, even at a prescribed
rational level between zero and one. Hard instances at each such control count
arise by requiring equal arm means of one integer covariate. Hardness also
holds under this rule for equal-sized arms where every unit has treatment
probability one half.
\end{abstract}

\section{A missing response can change a rank test}

A trial may admit only assignments that balance the two arms on baseline
covariates. Once the eligible list is in hand, an exact test with complete
responses is easy to describe. Rank the responses, add up the treated ranks,
and find how often an eligible assignment gives at least the sum actually
seen. The same list is harder to use if even one response is missing.
Putting that response at the bottom might lower the observed statistic.
It can also lower the statistics against which the observation is compared.

The issue is whether \emph{one} completion can make many comparisons pass
at once. The same missing response can have to lie above one observed response
and below another. In Example~\ref{ex:reversal}, putting the missing response
at either extreme gives a $p$-value of $1/30$. The largest possible value is
$2/30$. All units are equally likely to receive treatment, and an exact
balance condition produces the whole list.

Our starting point is an archived study~\cite{study} generated by
CausalSmith, the framework of Tan and Syrgkanis~\cite{CS}.
The study formulates the ordinary-midrank problem for an explicit list,
establishes finite-sample validity, enumerates weak orders and gives
both an interior example and a weighted hardness reduction.
It asks whether the number missing can be taken out of the exponent in
the running time and whether a uniform list generated by a fixed-dimensional
balance rule changes the answer~\cite{study}.
We give a fixed-parameter algorithm for pairs and a parameterized
hardness result starting with triples. A construction with a single
integer covariate answers the second question in the worst case.

\subsection{The maximum over completions}

There are $M$ units and a nonempty list $\mathcal C$ of distinct $c$-element
control sets, $1\le c<M$. Each $C\in\mathcal C$ has positive rational
probability $w_C$, with $\sum_C w_C=1$. All units outside $C$ receive
treatment. The realized control set is $A\in\mathcal C$. Under the sharp
null each unit has the same outcome under every assignment. Outcomes are
known for $M-k$ units. A \emph{completion} $y$ supplies arbitrary real
outcomes to the other $k$. For the ordinary midrank and the sum over a
control set write
\[
 r_i(y)=1+\#\{j:y_j<y_i\}
        +\tfrac12\#\{j\ne i:y_j=y_i\},
 \qquad R_C(y)=\sum_{i\in C}r_i(y).
\]
A tie block of size $b$ with $a$ units below it has doubled rank $2a+b+1$.
Since all ranks sum to $M(M+1)/2$, the upper tail of the treated rank sum
is the lower tail of the control sum. Our objective is
\begin{equation}\label{eq:objective}
 p(y)=\sum_{C\in\mathcal C}w_C\,\I{R_C(y)\le R_A(y)},
 \qquad \Pmax=\max_y p(y).
\end{equation}
The maximum exists. Each completion induces an ordered partition into
tie blocks. Conversely, every such partition extending the observed
weak order is realized by placing finitely many points in the gaps and
allowing equality with observed values. This argument includes empty
extreme gaps and the case of no observed responses.

For validity, follow~\cite{study}. See also~\cite{redraw} for general resampling laws.
For fixed full responses $y_0$, order the assignment scores $R_C(y_0)$
in increasing order and group equal scores. The random $p(y_0)$ is the
cumulative mass through the observed group. Groups whose cumulative mass
is at most $\alpha$ have combined probability at most $\alpha$. Whatever
the observation pattern, $y_0$ is one feasible completion, so
$\Pmax\ge p(y_0)$ pointwise. Thus rejecting when $\Pmax\le\alpha$ controls
size under the randomization law even when observation depends on treatment.
This argument gives no conditional guarantee given the realized pattern
of missingness. It assumes that the null defines an outcome for every unit.

\begin{example}[A decision at five percent]\label{ex:reversal}
The six-unit example of~\cite{study} already shows how
a restricted support can favor an interior completion. The following
construction puts this effect across a conventional testing level.

Take $34$ units with known outcomes $1,\ldots,33$ and one missing outcome $z$.
Refer to known units by their outcomes. Add $30$ units with outcomes
$-29,\ldots,0$, called the padding. Form $15$ control sets by adjoining
to all the padding one of
\[
 A_0=\{3,4\},\qquad B_0=\{1,7\},\qquad
 \{8,9\},\{10,11\},\ldots,\{32,33\}.
\]
Include their complements and give all $30$ assignments equal weight.
The realized set uses $A_0$. Its missing unit received treatment.

These assignments are precisely the half-size control sets balancing one
integer covariate. Give the two members of pair $j$ values $j,-j$ for
$j=1,\ldots,15$. Give units $2,5,6$ value $16$ each and the missing unit
value $-48$. These $34$ entries sum to zero and have total absolute value
$336$. The padding has one entry $29\cdot337$ and $29$ entries $-337$.
Equal means require zero sum. A proper nonempty part of the padding
contributes at least $337$ in absolute value, forcing all or none of it.
With all padding, exactly one listed pair must accompany it. With none,
the complement has all padding.

Every set with all padding has rank sum at most
$30\cdot31/2+30+2\cdot64=623$, less than half the total, $1040$.
Its complement cannot pass. The last $13$ pairs always exceed $A_0$
in rank sum. For the first two pairs the common padding cancels.
Subtracting $30$ from the rank of each original known unit gives
\[
\begin{array}{@{}lccc@{}}
\toprule
 & z<-29 & 1<z<3 & z>33\\
\midrule
\text{sum for }A_0 &9&9&7\\
\text{sum for }B_0 &10&9&8\\
p(y)&1/30&2/30&1/30\\
\bottomrule
\end{array}
\]
Only two assignments can ever pass, so $\Pmax=2/30$.
\end{example}

\subsection{The boundary}

The input consists of the observed weak order, the identities of the missing
units, the list and its weights, the realized row, and, for decision, a rational
cutoff. Write $s$ for its binary length and $m=|\mathcal C|$. An algorithm
is fixed-parameter tractable in $k$ if it uses $f(k)s^{O(1)}$ bit operations,
with the exponent independent of $k$. We use the standard characterization
of $\W$ by parameterized reduction to clique. Such a reduction takes
fixed-parameter time and bounds the output parameter by a function of the
input parameter. Hardness is witnessed here by reducing in the other
direction from multicolored clique, also known as partitioned
clique~\cite{Pietrzak,Fellows}. Its input is a graph
with $k$ color classes and the question is whether a clique meets every
class in one vertex.

\begin{theorem}[Pairs and triples]\label{thm:main}
For the one-sided maximum in~\eqref{eq:objective} the following hold.
\begin{enumerate}[label=(\roman*)]
\item If $c\le2$, the exact maximum is computable in $4^k\poly(s)$
bit operations, with arbitrary rational assignment probabilities.
\item For each fixed $c\ge3$ and uniform weights, deciding
$\Pmax\ge\alpha$ is $\W$-complete in $k$ and NP-complete.
This holds for each fixed rational $0<\alpha<1$ as well as when the
cutoff is supplied. The hard instances have distinct observed outcomes
and all missing units received treatment.
\item The reduction from a graph with $V$ vertices in $k$ equally sized
nonempty color classes
uses $O_{c,\alpha}(kV^3)$ units and $O_{c,\alpha}(kV^2)$ assignments.
It preserves $k$ exactly.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact balance]\label{thm:balance}
For each fixed $c\ge3$ the hard instances of \cref{thm:main} can have as their support
\emph{all} assignments balancing the means of a single integer covariate.
The hardness and the same size bounds also hold for equal arm
sizes with every unit treated with probability $1/2$, for any fixed rational
$0<\alpha<1/2$ in the one-sided test. For the two-sided test based on
absolute deviation from half the total rank sum in the equal-arm design,
they hold for every fixed rational $0<\alpha<1$.
In each case the integer magnitudes are polynomial in the number of units
and the complete uniform support is supplied.
\end{theorem}

For the uniform problem, complexity of exact maximization is already visible
at any fixed testing level in these ranges. The reduction avoids equality
at the cutoff, so replacing $\ge$ by $>$ preserves the hardness results.
A fixed-parameter algorithm for the hard cases would imply
$\FPT=\W$. The equal-arm construction has growing $c$.
We claim $\W$ membership only for fixed $c$. Supplying the support separates
the task of completing outcomes from the cost of finding or counting
eligible assignments.

\subsection{Connections to earlier work}

The statistical ingredients are Fisher's randomization principle~\cite{Fisher}
and Wilcoxon's rank statistic~\cite{Wilcoxon}. Maximizing a $p$-value
over nuisance values is classical~\cite{BergerBoos}. Here the maximization
uses the full set of possible responses. Li, Sheng and Yu~\cite[p.~7 and
Theorem~1]{Li} give an extreme-completion rule under complete randomization
with ties resolved by indices after randomly ordering the units.
For ordinary midranks, changing a tie size can change the reference
distribution. Restricting the support also gives observed units different
roles in the comparisons. Zeng, Adams and Bodenham~\cite[\S\S5.2--5.3]{Zeng}
develop bounds on the two-sample statistic and inference with ties and
arbitrary missingness. Heng, Zhang and Feng~\cite{Heng} use imputation and
reimputation in randomization tests. A parallel literature in observational
studies maximizes exact or asymptotic rank-test $p$-values over bounded
unobserved confounding in matched sets with multiple controls
\cite{Rosenbaum87,Rosenbaum02,GKR,Fogarty}; there the outcomes are observed
and the assignment law varies, whereas in~\eqref{eq:objective} the
assignment law is fixed and the maximization ranges over a single shared
completion of unobserved outcomes.

Restricted randomization and inference conditional on covariate balance have
a long history~\cite{Mehta,Morgan,Hennessy}. The \emph{cvcrand} software
of Yu et al.~\cite{Yu} illustrates the use of saved allocation lists in
cluster trials, with a different test statistic. Kallus~\cite[\S2.4]{Kallus}
describes the computational difficulty of designing balanced allocations.
Here the list itself is data. Our hard examples enforce exact equality
and may accept very few assignments. The results leave room for easier
algorithms for complete randomization, for a bounded alphabet of covariate
values, or for some broader balance tolerances.

The CausalSmith study~\cite{study} gives a search polynomial for each fixed $k$,
including a separate counting method for complete randomization. Its
four-control reduction from clique uses unequal weights, two observed
outcome levels and one missing response per \emph{vertex}. That last count
can be arbitrarily large at a fixed clique size. We instead use one missing
response per \emph{color}. Its location must specify a vertex, and comparisons
of ordinary rank sums must tell when two locations specify an edge.

\section{Two controls}

When $c=1$ a row passes just when its unit's outcome is at most the realized
control's outcome. If that control has a missing response, put it above all
others. Otherwise put all missing responses below it. This attains the
maximum. For $c=2$ we exploit the threshold graph of a pair comparison
\cite{CH,DHJ}. Its order of construction permits a dynamic program even
though the vertex weights, here ranks, are themselves unknown.

\begin{lemma}[Order of the blocks]\label{lem:marks}
Fix a completed order and write $r$ for a block's \emph{doubled} rank.
Let $\Lambda$ be the sum of the two realized doubled control ranks. Call a
block low if $2r\le\Lambda$ and high otherwise. Give it a signed mark and side
\[
   (r,0)\quad\text{if low},\qquad
   (\Lambda-r,1)\quad\text{if high}.
\]
Read the blocks in increasing lexicographic order of these pairs.
Low blocks are read from the bottom up and high blocks from the top down.
A control pair passes if both endpoints are low, or if its low endpoint
is read before its high endpoint.
\end{lemma}

\begin{proof}
Doubled ranks strictly increase between successive outcome levels. Thus
marks increase along each of the two indicated orders. Two lows sum to
at most $\Lambda$ and two highs to more than $\Lambda$. For a low rank $r$
and a high rank $r'$, the test is $r\le\Lambda-r'$. At equal numerical
marks the low block is read first, as required for the weak inequality.
\end{proof}

\begin{proposition}\label{prop:dp}
With two controls the maximum in~\eqref{eq:objective} is the largest
terminal path weight in a directed acyclic graph with $4^k\poly(M)$
transitions.
\end{proposition}
\begin{proof}
Guess the doubled ranks of the two members of $A$ in $\{2,\ldots,2M\}$,
hence their sum $\Lambda$. For each guess start with no units placed.
A state remembers the sets $L,H$ already placed at the low and high
ends and the last mark and side, or a special initial symbol.

Choose one end and a nonempty block $B$ of unplaced units. Its observed
part is empty or exactly the next intact observed tie block at that end.
Its other members may be any subset of the unplaced missing units.
The proposed doubled rank is
\[
 r=\begin{cases}
  2|L|+|B|+1 &\text{at the low end},\\
  2M-2|H|-|B|+1 &\text{at the high end}.
 \end{cases}
\]
Require the proposed side to agree with Lemma~\ref{lem:marks} and the
new mark and side to be strictly later than the last. Check the guessed
rank of each member of $A$ in $B$. Add $B$ to the chosen end and update
the last mark and side.

On either move, earn the weight of all listed pairs between $B$ and $L$.
On a low move also earn the weight of all pairs within $B$. No other
weight is earned. The state is sufficient to evaluate these rules. The
number placed strictly increases, so keep the largest accumulated weight
at each state. Accept only states with every unit placed.

Indeed, each completed order with the guessed ranks gives a path by
Lemma~\ref{lem:marks}. Conversely, read the low blocks of a terminal path
in insertion order and then its high blocks in reverse insertion order.
This is a valid completed weak order. The numbers already placed at
the respective ends certify the ranks used by every transition. Its
blocks were inserted in the order of the lemma and the realized ranks
were checked along the way. Every passing pair earns its weight once,
when its last endpoint is inserted. All terminal path weights therefore
equal the corresponding $p(y)$.

The observed labels in $L,H$ are an initial and a terminal sequence of
intact observed blocks, specified by two integers. The next observed part
of $B$ has at most two choices once the side is chosen. Each missing label
is in one of $L,H,B$ or the remainder. Thus across all states there are
at most $4^k$ ways to describe the missing portion of a transition.
Guesses and signed marks take polynomially many values. This proves the
transition bound. Scanning the list on every move costs a polynomial
factor. Clearing rational denominators by their product uses only a linear
number of bits in their total input length, and the sums are bounded by
that product. Standard integer arithmetic gives the bit bound of
\cref{thm:main}(i).
\end{proof}

\section{A short description by local constraints}

For uniform lists the upper complexity bound for fixed $c$ is useful in
its own right. Merely guessing $k$ positions and then running a polynomial
computation would not give the desired classification. The crucial point
is that the rank of a known unit can be checked locally once we specify
which missing blocks surround it.

\begin{proposition}\label{prop:member}
With uniform weights and each fixed $c$, the decision problem belongs
to $\W$ in $k$. With arbitrary rational weights and unrestricted $c$ it
belongs to NP.
\end{proposition}
\begin{proof}
A full weak order is a polynomial certificate for the second assertion.
For the first we give a constraint system with few variables and small
constraints. The system chooses an order of the missing responses and
checks all rows against a guessed value $\Lambda$ of the realized
doubled rank sum.

Give the $g$ observed levels the codes $1,3,\ldots,2g-1$ in order.
Use $k$ ordered slots for the missing responses. A map $\pi$ from their
labels to the slots specifies which tie together. An unoccupied slot is
allowed. Each slot $j$ has a location variable
$u_j\in\{0,\ldots,2g\}$. An odd code joins the corresponding observed
level and an even code specifies a gap. For $i<j$ require
$u_i\le u_j$, with equality allowed only at an even code.
In a common gap slots occur in their index order. These rules describe
exactly the possible completions up to ties and order. Every order
can be encoded by assigning its missing tie blocks to consecutive slots
and putting all unused slots in the final gap. Store $(\pi,\Lambda)$
as one variable with $k^k(2cM+1)$ choices, allowing
$\Lambda=0,\ldots,2cM$ and counting one empty map when $k=0$.

The doubled rank of a missing unit is fixed by this variable and
the location of its own slot. Indeed, $\pi$ determines the sizes of
all earlier slots and of its own. The location determines the numbers
of observed outcomes strictly below and tied with it. An observed unit
can coincide with a slot or lie between consecutive slots, including
the two outer regions. Whether it has a given one of these $2k+1$
types can be checked from at most two neighboring locations. Once the
type is known, its doubled rank follows from the recorded order and
the slot sizes. For a missing label its type is simply its slot.

Order the members of each row by a fixed ordering of labels. For each
of the $D=(3k+1)^c$ strings of types form a table with two entries per
input. The first counts rows with that string and doubled sum at most
$\Lambda$. The second is one if $A$ has that string and doubled sum
\emph{equal} to $\Lambda$, zero otherwise. The input consists of
$(\pi,\Lambda)$ and at most $2c$ locations. Crucially, their indices
depend only on the string, even as the labels vary. One scan of the list
suffices to evaluate a table at any such input.

In a fixed order of the tables use a counter in
$\{0,\ldots,m\}\times\{0,1\}$ before and after each step, sharing the
counter between successive steps. One constraint per table requires
that the new counter be the old one plus its two entries.
A single boundary constraint requires that both totals start at zero,
that the final count be at least $\lceil m\alpha\rceil$, and that
the final bit be one. For legal locations every row has exactly one
string, so neither counter can overflow. The bit certifies the guess
$\Lambda$, and the count is exactly the number of passing rows.

Including one order test for each ordered pair of slots, vacuous for
$i\ge j$, there are $Q=1+k^2+D$ constraints of arity at most $2c+3$.
Use the dual encoding of the constraints~\cite{DP,BvB,SW} followed by
the binary constraint graph construction~\cite[\S2.3]{Marx}. Give each
constraint its own color and a vertex for each satisfying tuple. Join
tuples of different colors exactly when they agree on shared variables.
A clique of size $Q$ is equivalent to a solution. All domains can use a
common product of size
\[
 R=k^k(2cM+1)(2g+1)\,2(m+1),
\]
ignoring unused components. The graph thus has at most $QR^{2c+3}$
vertices. The tuples, their acceptance tests and the compatibility
edges can be generated in $f_c(k)s^{O_c(1)}$ time. This proves
membership.
\end{proof}

The running totals explain the uniformity condition in this argument.
Arbitrary binary weights may give a range of totals exponential in their
encoding length, even though any one total has polynomial bit length.

\section{Three controls}

We construct a list for a graph with $k\ge2$ color classes, each with
$n\ge1$ vertices. Edges are simple and run between colors. Let $E$ be
their number and let $b$ be the largest number of edges induced by choosing
one vertex from every color. The list will have $k$ missing units. Each
missing outcome must lie in its color's interval if many comparisons are
to pass. Within that interval its position can select a vertex.
For each edge, eight comparisons contribute at most four successes plus
one if both its endpoints are selected. These bounds will be attained
simultaneously.

There are two constraints on this plan. Each comparison must be a sum of
three actual midranks against the \emph{same} realized sum, and repeated
comparisons must use different rows. We also arrange that each triple has a
unit belonging to no other triple, called a \emph{private unit}. This extra
property will allow one balancing variable to generate exactly the list.
The strategy of forcing vertex choices before counting edges has a parallel
in reductions for maximum feasible subsystems of linear constraints
\cite[\S5]{GK}. The weighted construction of~\cite{study}
also encodes clique through rank comparisons.

\subsection{Position tests}

Place $N$ known units at outcomes $1,\ldots,N$. The other $k$ units,
denoted $m_1,\ldots,m_k$, have missing outcomes $y_1,\ldots,y_k$.
Let
\[
 \ell_i=\#\{p\in\{1,\ldots,N\}: p<y_i\},\qquad
 q_i=\#\{p\in\{1,\ldots,N\}: p\le y_i\}.
\]
In particular $q_i-\ell_i$ is zero or one. We return to ordinary
undoubled ranks throughout this section.

Choose integer intervals $[s_i,t_i]$, with $s_1\ge1$, and an extra
endpoint $s_{k+1}<N$, so that
\begin{equation}\label{eq:separation}
 s_i<t_i,\qquad s_{i+1}\ge t_i+3k+4\quad(1\le i\le k).
\end{equation}
Call a known place greater than $s_{k+1}$ high. The actual controls
are three high units with places summing to $T$. Additional high units
will complete the following rows. The last column prescribes the sum
of their \emph{places} before any missing outcomes are inserted.
\begin{equation}\label{eq:tests}
\begin{array}{@{}lll@{}}
\toprule
\text{row}&\text{specified controls}&\text{sum of remaining places}\\
\midrule
 F_i(x)&m_i&T+k-i-x\\
 S_i&s_i&T+k-s_i-(i-1)\\
 D_{ij}(p,z;e)&p,z&T+2k-p-z-(i+j-2)-e\\
\bottomrule
\end{array}
\end{equation}
Here $x$ is an integer, $i<j$ in the last row, $p\in[s_i,t_i]$,
$z\in[s_j,t_j]$, and $e\in\{0,1\}$. A row passes if its rank sum is
at most the actual one. We will use several copies of $F_i(t_i)$ and
$S_i$ as guards. Copies use different pairs of remaining places with
the same prescribed sum.

\begin{lemma}[Forcing the intervals]\label{lem:guards}
Suppose for every $i$ some copy of $F_i(t_i)$ and some copy of $S_i$ pass.
Then $s_i<y_i<s_{i+1}$ and $s_i\le q_i\le t_i$ for every $i$.
In these circumstances the following rules hold.
\begin{enumerate}[label=(\alph*)]
\item $F_i(x)$ passes exactly when $q_i\le x$.
\item If $D_{ij}(p,z;e)$ passes, then
$\I{q_i<p}+\I{q_j<z}\le e$. The converse holds when no missing
response ties a known outcome.
\end{enumerate}
Every integer choice $q_i\in[s_i,t_i]$ is realized with all guards passing
and no ties by setting $y_i=q_i+1/2$.
\end{lemma}

\begin{proof}
A known place $p$ has rank between $p$ and $p+k$.
Before knowing anything else, a passing $F_i(t_i)$ gives
\[
  \ell_i+1\le r_{m_i}
       \le T+3k-(T+k-i-t_i)=t_i+2k+i.
\]
Hence $\ell_i<s_{i+1}-1$, so $y_i<s_{i+1}$. All missing outcomes now
lie below every high place. Its rank is its place plus $k$, and the
realized sum is $T+3k$.

A passing $S_i$ requires $r_{s_i}\le s_i+i-1$. All $i-1$ earlier
missing units are strictly below $s_i$, by the bound just proved.
Thus no other missing unit can be below or tied with $s_i$. This forces
$y_i>s_i$ and puts the missing units in increasing order. Consequently
\[
 r_{m_i}=i+\frac{\ell_i+q_i}{2}.
\]
The two remaining ranks in $F_i(x)$ sum to $T+3k-i-x$.
Since $x$ is integral and $q_i-\ell_i\in\{0,1\}$, this comparison is
equivalent to $q_i\le x$. In particular $q_i\le t_i$.

For $p\in[s_i,t_i]$ the earlier missing units contribute $i-1$ to its
rank, and the later ones contribute nothing. Unit $m_i$ adds one when
$q_i<p$, half when $y_i=p$, and zero otherwise. Thus
\begin{equation}\label{eq:pairlower}
 r_p\ \ge\ p+i-1+\I{q_i<p},
\end{equation}
with equality in the absence of a tie. Apply this to $p,z$ and add the
high rank prescribed in~\eqref{eq:tests}. This proves (b). For the stated
half-integer placements the missing units are in the required order,
$r_{s_i}=s_i+i-1$ and $r_{m_i}=i+q_i$, so every guard passes.
\end{proof}

The direction of~\eqref{eq:pairlower} is useful. We need an upper bound
on the number of successful comparisons for arbitrary completions and
a matching construction for some completions. This avoids assuming that
ties can generally be discarded.

\subsection{Counting one edge}

Number the vertices $1,\ldots,V=kn$ consecutively in color order.
For vertex $a$ of color $i$ give an integer interval
$[u_a,v_a)\subseteq[s_i,t_i]$ with $u_a>s_i$ and $v_a\le t_i$.
Each $u_a<v_a$ and intervals in one color are disjoint. Say $a$ is selected if
$u_a\le q_i<v_a$. A color may select no vertex.

For an edge from $a$ in color $i$ to $d$ in color $j>i$, put
\[
 B(p,z)=\I{q_i\ge p}\I{q_j\ge z},
 \qquad O(p,z)=\I{q_i\ge p\ \text{or}\ q_j\ge z}.
\]
The two choices $e=0,1$ in $D_{ij}(p,z;e)$ have these respective upper
bounds on their success indicators, attained without ties. We have
\begin{align*}
 \I{a,d\text{ both selected}}
 &= B(u_a,u_d)+B(v_a,v_d)-B(v_a,u_d)-B(u_a,v_d),\\
 -B(p,z)&= O(p,z)+\I{q_i<p}+\I{q_j<z}-2 .
\end{align*}
The first identity expands a product of two differences. The second
follows by checking whether neither, one, or both thresholds are met.

\begin{lemma}[Eight rows per edge]\label{lem:eight}
For each edge use
\[
 \begin{array}{ll}
 D_{ij}(u_a,u_d;0),\quad D_{ij}(v_a,v_d;0),\\[2pt]
 D_{ij}(p,z;1),\quad F_i(p-1),\quad F_j(z-1)
   &\text{for }(p,z)\in\{(v_a,u_d),(u_a,v_d)\}.
 \end{array}
\]
Under the hypotheses of Lemma~\ref{lem:guards}, at most four of these
rows pass plus one if both endpoints are selected. Equality holds in
the absence of ties.
\end{lemma}
\begin{proof}
Substitute the two identities above into the success bounds from
Lemma~\ref{lem:guards}. Each negative product uses a three-row sum
minus two. Moving both constants to the other side gives four.
\end{proof}

\begin{proposition}[Exact number of successes]\label{prop:score}
Suppose the list consists of the realized row, $H>8E$ copies of each
of the $2k$ guards, the eight rows per edge, and any number of rows
that always fail. Subject to~\eqref{eq:separation} and the place
requirements in~\eqref{eq:tests}, the maximum number passing is
\begin{equation}\label{eq:maxsuccess}
  1+2kH+4E+b.
\end{equation}
\end{proposition}
\begin{proof}
If any guard has no passing copy, at most
$1+(2k-1)H+8E<1+2kH$ rows pass. Otherwise Lemmas~\ref{lem:guards}
and~\ref{lem:eight} give the upper bound, since the selected vertices
can be extended to one per color without losing induced edges.
Choose one vertex per color attaining $b$, put each $q_i$ at the left
endpoint of its selected interval, and use the half-integer placements.
All guard copies and the realized row pass. Lemma~\ref{lem:eight} now
gives equality in~\eqref{eq:maxsuccess}.
\end{proof}

\subsection{Distinct triples with private units}

We show explicitly that the prescribed comparisons can coexist. The
single remaining place in a $D$ row must identify its edge and the two
thresholds. We use the elementary Sidon property below. The encoding by
an integer and its square is related to the classical modular construction
of Erd\H{o}s and Tur\'an~\cite[\S I]{ET}. Here a larger range lets us use
ordinary squares.

\begin{lemma}\label{lem:sidon}
For $1\le a\le V$ let $Q_V(a)=a+2Va^2$. The sum
$Q_V(a)+Q_V(d)$ determines the unordered pair with multiplicities.
\end{lemma}
\begin{proof}
Reduction modulo $2V$ determines $a+d$, since $2\le a+d\le2V$.
It then determines $a^2+d^2$, hence $ad$. The two roots of the
corresponding quadratic give the pair.
\end{proof}

\begin{lemma}[Place allocation]\label{lem:allocation}
For $H>8E$ and any integer $L\ge 1+2kH+8E$ one can construct the list
of Proposition~\ref{prop:score} with $L$ distinct triples, each with a
private unit, in time polynomial in $V$ and $L$. The number $M=N+k$
of units is polynomial in $V,L$ and satisfies $M\ge5L+10$.
\end{lemma}

\begin{proof}
For each vertex $a$ of color $i$ set
\[
  P_a=(2k+3)Q_V(a),\qquad
  u_a=P_a-(i-1),\qquad v_a=u_a+d_i,\qquad d_i=i+1 .
\]
Let $s_i$ be one less than the first $u_a$ of color $i$ and $t_i$ the
last $v_a$ of that color. Set $s_{k+1}=t_k+3k+4$.
Consecutive $P_a$ differ by at least $(2k+3)(1+6V)$, which gives disjoint
vertex intervals and~\eqref{eq:separation} even across a change of color.

Take
\[
 W=s_{k+1}+6L+20k+100,\qquad T=12W,\qquad N=13W.
\]
Use $4W-1,4W,4W+1$ for the realized controls. The remaining place
in a $D$ row of the edge $(a,d)$ is
\[
 T+2k-P_a-P_d-\delta,\qquad
 \delta\in\{0,\ d_i+d_j,\ d_i+1,\ d_j+1\},
\]
in the order of the lower, upper, first mixed and second mixed
thresholds of Lemma~\ref{lem:eight}. These offsets are distinct because
$2\le d_i<d_j$. They are strictly smaller than $2k+3$.
The residue of the required place therefore determines $\delta$.
Dividing the remaining sum by $2k+3$ and using Lemma~\ref{lem:sidon}
recovers the endpoints. Hence each such place is private to one row.
All these places lie strictly between $10W$ and $13W$, since
$P_a\le P_V=t_k-2$.

Number all occurrences of $F$ and $S$ rows consecutively, starting at
one, including the unary rows used for edges. Occurrence $r$ uses
$5W+r$ and the difference between its prescribed sum and $5W+r$.
The first place lies in $(5W,6W)$ and the second in $(6W,8W)$,
using $r\le L$ and $0\le x,s_i\le s_{k+1}$ in these rows.
The first place is private even when the second is shared.

Fill out the list with disjoint triples of consecutive places in $[8W,9W)$.
There is room since $W>3L$. Their sums always exceed $T+3k$.
All specified low places are below $W$, so the remaining ranges just
described are separate. This gives the required privacy and size bounds.
\end{proof}

\subsection{A prescribed cutoff}

\begin{lemma}\label{lem:cutoff}
For each fixed rational $0<\beta<1$ the list in
Lemma~\ref{lem:allocation} can be chosen in polynomial time so that
$\Pmax>\beta$ in a yes instance of multicolored clique and $\Pmax<\beta$
in a no instance.
\end{lemma}
\begin{proof}
Write $\beta=a/d$ in lowest terms with $0<a<d$. Take
\begin{align*}
 H&=8Ed+1,
 &U&=1+2kH+4E,\qquad B=1+2kH+8E,\\
 J&=U+\binom{k}{2},
 &L&=\left\lfloor\frac{dJ-1}{a}\right\rfloor .
\end{align*}
Here $H>8E$ and $(d-a)B>4Ed$, so $aB<dU\le dJ$ and $L\ge B$.
The rounding ensures
\[
   d(J-1)<dJ-a\le aL <dJ .
\]
The maximum count in~\eqref{eq:maxsuccess} is $U+b$. It equals $J$
exactly for a multicolored clique and is otherwise at most $J-1$.
Divide by $L$. The numbers of rows and units are polynomial for fixed
$\beta$. The separation from $\beta$ is at least $1/(dL)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Part (i) follows from Proposition~\ref{prop:dp} and the one-control rule.
For part (ii) take $\beta=\alpha$ in Lemma~\ref{lem:cutoff}. The number
of missing responses is the number of colors. For any larger fixed $c$
give every assignment $c-3$ additional common controls with known outcomes
above all original known outcomes. Their ranks cancel in every comparison.
Original known units keep their ranks and original missing units can only
gain rank. The realized triple uses only known units, so adding controls
cannot turn a failed comparison into a success. The maximizing completion
in Proposition~\ref{prop:score} lies below the added outcomes and preserves
all comparisons. Thus the maximum is unchanged.

Membership follows from Proposition~\ref{prop:member}. For the lower
bounds, take a graph with $v$ vertices and $2\le k\le v$, since smaller
or larger targets are trivial. Make a copy of the vertex set in each of
$k$ colors and join copies in
different colors exactly for original edges. This is the vertex-copy
construction of Pietrzak~\cite[\S2, Theorem~4]{Pietrzak} and
Fellows et al.~\cite[\S2, Lemma~1]{Fellows}, with irrelevant within-color
edges omitted. The desired clique size is unchanged, so NP-hardness
from clique~\cite{Karp} and parameterized hardness both follow.

For part (iii), the edge count is at most $V^2$, so
$H=O_\alpha(V^2)$ and $L=O_\alpha(kV^2)$. The largest vertex code is
$P_V=O(kV^3)$, hence $W$ and the population size are $O_{c,\alpha}(kV^3)$.
Even writing one membership bit per unit per assignment, together with
all labels and the scalar covariate below, uses $O_{c,\alpha}(k^2V^5)$ bits.
Thus an $f(k)s^{o(k)}$ algorithm would give a $g(k)v^{o(k)}$ algorithm
for $k$-clique on $v$ vertices, by setting $V=kv$. This is a transfer of
running times. It uses no conjecture about the optimal exponent for
clique, a distinction of interest given the improvement of
Vassilevska Williams and Zamir~\cite{VZ}.
\end{proof}

\section{Generating the support by exact balance}

The remaining question is whether controlling a small number of covariate
means prevents the family of comparisons used above. We first show how
a private unit in each triple allows an exact description of the family.
Every coordinate will use $O(\log M)$ bits.

\begin{lemma}[A scalar realizing prescribed triples]\label{lem:scalar}
Let $\mathcal T$ be a family of $L\ge1$ triples on $M\ge5L+10$ units,
each triple possessing a private unit. There is an integer vector $x$
with zero total and $\max_i |x_i|\le16M^4$ such that
\[
   |C|=3\quad\Longrightarrow\quad
   \left(\sum_{i\in C}x_i=0\ \Longleftrightarrow\ C\in\mathcal T\right).
\]
It can be computed in polynomial time.
\end{lemma}
\begin{proof}
Choose one private unit in each triple as a pivot. Choose a spare unit
$z$ outside all triples, possible since at most $3L$ units occur. Number
the units $1,\ldots,M$. Write $B_0=4M^3$. Give every unit $i$ other than
a pivot or $z$ the free value
\[
 x_i=B_0+Q_M(i)\in(B_0,2B_0).
\]
Each pivot gets the negative of the sum of its two companions, both free.
It therefore has value in $(-4B_0,-2B_0)$. Finally give $z$ the negative
sum of all other entries. That sum exceeds
$(M-L-1-4L)B_0\ge9B_0$, and its magnitude is at most $4MB_0$.

A zero-sum triple cannot contain the spare, since even two free values
cannot offset it. Signs and magnitudes force exactly one pivot. Its two
companions are forced by Lemma~\ref{lem:sidon}. Conversely, the sum in
each prescribed triple is zero by construction.
\end{proof}

When the total of $x$ is zero, equal arm means are equivalent to a zero
control sum. Combining Lemmas~\ref{lem:allocation} and~\ref{lem:scalar}
therefore proves the first assertion of \cref{thm:balance} for three
controls. This uses only the labels of the prescribed assignments to
set a covariate.
The design and outcomes can be specified jointly before randomization.

\begin{lemma}[Additional common controls]\label{lem:fixed}
If $d\ge1$ and $M>d+6$, one integer covariate of magnitude at most
$33M^7$ generates exactly the prescribed triples enlarged by $d$ common
controls.
\end{lemma}
\begin{proof}
Extend $x$ by zero on the $d$ new units. For a second vector $z$, give
each new unit value $-3$ and each original unit $d$, except that the spare
gets $(4-M)d$. Its total is zero. A set of $d+3$ controls with zero $z$ sum
cannot contain the spare, since the remaining $d+2$ coordinates contribute
at most $(d+2)d<(M-4)d$. With $j$ original units its sum is then
$jd-3(d+3-j)$, zero exactly at $j=3$. Thus all the added controls are
required. Since $\sum_i|x_i|\le16M^5$, the integer covariate
$x+(16M^5+1)z$ has zero sum on a set exactly when both component sums
vanish. By Lemma~\ref{lem:scalar} the allowed triples are precisely the
desired ones, and $|z_i|\le M^2$ gives the claimed bound.
\end{proof}

For fixed $c>3$ take $d=c-3$. In the formula for $W$ in
Lemma~\ref{lem:allocation}, reserve room for $L+d$ rows while still using
only the $L$ prescribed rows. This gives $M\ge5(L+d)+10>d+6$.
The maximum in~\eqref{eq:maxsuccess} depends only on the graph and
the guard count, so this increase of $W$ does not affect the cutoff.
Apply Lemma~\ref{lem:fixed} and give the added units the high outcomes
used in the proof of \cref{thm:main}.

\subsection{Equal-sized arms}

Put $q=M-6$ and add $q$ new units $P$ below every original observed
outcome, at distinct known values. There are now $2a$ units with
$a=M-3=q+3$. Use the $L$ control sets
\[
 P\cup C,\qquad C\in\mathcal T,
\]
and all $L$ complements, with weight $1/(2L)$ each. The realized controls
are $P\cup A$. Every unit is treated with probability $1/2$.

\begin{lemma}\label{lem:paddedbalance}
One integer covariate of magnitude at most $17M^6$ generates exactly this support
by equality of the two arm means.
\end{lemma}
\begin{proof}
Extend $x$ by zero on $P$. Let $z$ vanish off $P$, take value $q-1$ on
one member of $P$, and $-1$ on each of its other members. Its total is
zero. On any subset its sum vanishes precisely when that subset contains
all or none of $P$. Use the single covariate
\[
 x+\left(16M^5+1\right)z.
\]
Since $\sum_i|x_i|\le16M^5$, a subset has zero sum exactly when both its $x$ and its $z$ sums vanish.
A zero-sum subset of size $a$ containing all of $P$ therefore leaves a
triple from $\mathcal T$. If it contains none of $P$, apply the same
argument to its complement. Each original coordinate has magnitude at most $16M^4$, and each new
coordinate has magnitude at most $M(16M^5+1)\le17M^6$.
\end{proof}

\begin{lemma}[Effect on the tail]\label{lem:paddedscore}
In the enlarged design the maximum one-sided $p$-value is half the
original $\Pmax$. The maximum two-sided $p$-value, using absolute
deviation of the rank sum from half the total, equals the original
$\Pmax$.
\end{lemma}
\begin{proof}
For any completion every $P\cup C$ has rank sum at most
\[
 \frac{q(q+1)}2+qk+6a < \frac{a(2a+1)}2,
\]
since each padding rank can increase by at most $k$ and the triple
contributes at most $6a$. The strict inequality follows on substituting
$q=a-3$ and $a\ge 2k+8$, as ensured by the construction. Thus the
realized sum and all sums with the padding are below the center, while
all complements are above it. No complement passes the one-sided test.
For the two-sided test each original comparison is counted twice if
it passes and zero times otherwise.

It remains to show that the largest number of passing rows \emph{with}
the padding is unchanged. All known original units gain exactly $q$
ranks compared with the order on the original units alone. A missing unit
above the padding gains exactly $q$ as well. Hence the half-integer
witnesses of Proposition~\ref{prop:score} achieve the same count.
For the converse, the padding sum cancels from comparisons between
rows containing it. If some guard has no passing copy, the same loss
of $H$ successes gives the required upper bound. Otherwise, for each
$i$, either $y_i$ is at or below some padding unit, hence $y_i<s_{i+1}$,
or $y_i$ lies above the padding and the passing $F_i(t_i)$ gives
$y_i<s_{i+1}$ just as in Lemma~\ref{lem:guards}. All missing units
are therefore below the high places. The $S_i$ comparisons use only
known original units in their triples and force $y_i>s_i$ as before.
Every missing unit is now strictly above the padding, so the comparisons
are exactly the original ones. This proves the count and both tail
identities.
\end{proof}

\begin{proof}[Proof of \cref{thm:balance}]
For the equal-arm one-sided test choose $\beta=2\alpha$ in
Lemma~\ref{lem:cutoff}. For the two-sided test choose $\beta=\alpha$.
Lemmas~\ref{lem:paddedbalance} and~\ref{lem:paddedscore} give the required
instances, still with precisely $k$ missing outcomes. The additional rows
and entries require only polynomial time. Both the population size and the
list size grow by at most a factor of two.
\end{proof}

\section{Scope}

The boundary concerns exact optimization with a single completed response
vector and ordinary midranks. It is a worst-case result for listed designs.
The hard families have many distinct covariate levels and can have sparse
supports. They do not imply hardness for a completely randomized design
given only its arm sizes. Even within the hard families the separation at
the prescribed level can shrink with the list size; additive
approximation at fixed accuracy lies outside the scope of these
hardness reductions.

\paragraph{Formal verification.}
Earlier Lean work in PaperLib~\cite{PaperLib} treats doubled midranks,
canonical tie patterns and rank sums under uniform sampling. It also
formalizes the parameterized reduction from clique to multicolored
clique. The validity check uses the sufficient condition for redraws
in~\cite{redraw} with the design law on every row. For the optimization
claims our development counts passing assignments, with integer weights
in the pair algorithm. It proves equality of the sets
of attainable scores in Proposition~\ref{prop:dp} and checks both
directions of the correspondence between a completion and a path,
including when all recorded values are held fixed.
The formal recurrence computes optimal suffixes. It uses one table
update per transition from a reachable state, at most
\[
   (2M+1)^3(8M+2)(M+1)^3\,4^k
\]
updates including the rank guesses. The bound counts updates only.

For triples, the formal argument compares ordinary doubled midranks
under arbitrary real completions, derives the disjoint windows from
the guards and proves the exact maximum in~\eqref{eq:maxsuccess}.
Starting with a finite simple graph it proves strict separation at the
prescribed level. The verified probabilities use all control sets of
the required size whose arm means agree on the scalar covariate.
They are computed from the full empirical ranks. The development checks
the fixed-control construction and both equal-arm maxima, including
the actual support sizes and each unit's marginal treatment probability
in the equal-arm case.

In the reverse direction, the formal proof of Proposition~\ref{prop:member}
takes the required number of passing rows as its input threshold.
It constructs the local constraints, proves the equivalence with a
$Q$-clique and verifies the bound $QR^{2c+3}$ on the number of vertices.
The running times, including the work of generating transitions and
graph edges, the bit costs and the complexity-class consequences are
proved in the text.

\paragraph{Acknowledgments and use of AI.}
The problem formulation and earlier statistical results come from the
archived CausalSmith study~\cite{study}. Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon assisted with the mathematical
development, literature review, exposition, numerical checks, and Lean
formalization under the author's direction.

\end{document}